\documentclass[11pt,a4paper]{article}
\usepackage[margin=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Absolute radial recoil-wavefront bias from relative nonlinear Rabi scans},pdfauthor={Lin Tao},pdfsubject={Sharp deterministic minimax precision}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\left\|#1\right\|_{\infty}}
\newcommand{\coef}{\mathrm{coef}}
\title{Absolute radial recoil-wavefront bias from relative nonlinear Rabi scans: sharp deterministic precision with an on-axis anchor}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\small \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\\small ORCID \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{27 December 2026 (Rev. 1, AI and citation clarification)}
\begin{document}
\maketitle
\begin{abstract}
Intensity-dependent selection of atoms makes a radial wavefront contribution to recoil a normalized weighted average. We study whether a complete relative scan can determine its absolute value at the working intensity, given a precisely known truncated thermal cloud, a calibrated Gaussian-beam Rabi selection law and one independently trusted on-axis value. For arbitrary real radial profiles with fixed positive $C^2$ jet caps in squared radius, exact scans are injective after anchoring, despite the absence of the zeroth transformed moment. With deterministic uniform scan noise $\delta$, the minimax absolute-bias error is of sharp order $[\log\log(1/\delta)/\log(1/\delta)]^4$. The upper proof extracts moments by oversampled polynomial interpolation entirely within the measured squared-pulse interval, then uses a signed Fej\'er-power endpoint kernel whose first moment vanishes exactly. The lower proof constructs anchored, weighted Legendre profiles that are factorially invisible throughout the scan, including the exactly normalized baseline subtraction. Achieving error $\varepsilon$ consequently requires and, up to constants in the exponent, is guaranteed by precision $\exp[-\Theta(\varepsilon^{-1/4}\log(1/\varepsilon))]$. This is an information bound for a fixed radial model, not an experimental performance estimate.
\end{abstract}

\section{Introduction}
Recoil metrology is sensitive to wavefront distortion because atoms sampled by an intensity-dependent transfer probability need not represent the unselected cloud. Direct observations of enhanced local photon recoil in distorted optical fields \cite{bade} make this correlation physically significant. The normalized conditional weighting in their Eq.~(3) is a direct physical antecedent. In that work, intensity-dependent Bloch transfer and filtering were used to select atoms; the filtering involved Landau--Zener losses and transverse atomic motion between pulses. The selection mechanism there is not the single-pulse sinusoidal law studied here. For broad recoil and fine-structure-constant metrology context, see \cite{clade,morel}.

For a self-contained comparison with a finite-dimensional linearized selection model, let $p_s=p_1+(s-1)\dot p$ be a normalized density family and $\Delta_0(s)=\int(\beta_2u+\beta_4u^2)p_s\dd u$. Set $m_j=\int u^jp_1\dd u$ and $\mu_j=\int u^j\dot p\dd u$. With $(m_1,m_2)=(4,32)$ and $(\mu_1,\mu_2)=(3/5,39/5)$ as illustrative fixed moments, a change $(\Delta\beta_2,\Delta\beta_4)=(-\mu_2\tau,\mu_1\tau)$ leaves $\Delta_0(s)-\Delta_0(1)$ unchanged for all $s$ in this linear model, whereas the working-point bias changes by $(m_2\mu_1-m_1\mu_2)\tau=-12\tau$. This elementary identity follows by expanding the first two moments of $p_s$; it is not an alias for the calibrated nonlinear observation below. We use neither those moment values nor a linearized selection prior in the theorem.

A relative intensity scan subtracts its own working-point reading. Thus it is insensitive to any constant added to the underlying radial bias, even for a perfectly calibrated selection law. Finite-dimensional polynomial models can also exhibit exact finite-scan aliases or very small singular values. Neither phenomenon by itself answers whether the full continuous nonlinear scan, together with an independent anchor, resolves the absolute bias for a general smooth radial profile. Nor does exact identifiability give a useful noise modulus.

We solve that question for a fixed positive compact aperture and a fully known thermal density, using the exact nonlinear normalized Rabi weight. The mathematical connection is to compact-interval Hausdorff moments: Gerth et al. \cite{gerth} distinguish full moment inversion from recovery of an endpoint functional in a Sobolev setting. Their Section~7.2, Theorem~2, gives conditional endpoint bounds of square-root type for an $H^1$ derivative bound and a power $2/3$ with a logarithmic correction for a bounded first derivative, with error measured in the native moment $\ell^2$ norm. Our native observations are not moments in a sequence norm. The trigonometric scan adds factorial attenuation before the moment problem is reached, and the target is a centered endpoint value with a pointwise $C^2$ prior. The proof below uses no inverse-modulus theorem from that literature. It gives matching orders by explicitly controlling noise and truncation in extraction, endpoint approximation, and an indistinguishable pair of anchored profiles.

\section{Frozen experiment and main result}
Let $u=r^2$ be squared transverse radius, $0\le u\le U$, where $U>0$ is fixed. Fix $\sigma^2,w_0^2>0$ and the dimensionless calibrated pulse parameter $s\in I=[1/2,3/2]$. The probability density and selection weight are
\begin{align}
\rho(u)&=\frac{e^{-u/\sigma^2}}{\sigma^2(1-e^{-U/\sigma^2})},&
W(s,u)&=\sin^2\!\left(\frac{\pi}{2}s e^{-2u/w_0^2}\right),\\
Z(s)&=\int_0^U \rho W(s,u)\dd u,&
B_\psi(s)&=\frac{\int_0^U\rho W(s,u)\psi(u)\dd u}{Z(s)}.
\end{align}
The model uses conditional selection; $Z$ is not an extra observed unknown. The quantity $\psi(u)$ is an effective signed radial contribution to the recoil bias, in a fixed bias unit. Only
\begin{equation}
 D_\psi(s)=B_\psi(s)-B_\psi(1),\qquad b=B_\psi(1)
 \label{eq:data}
\end{equation}
is scanned (the second expression specifies the unobserved target). A known on-axis bias can be subtracted before analysis and added back to the result. We formulate the calibrated residual prior with zero anchor:
\begin{equation}
\mathcal P=\{\psi\in C^2([0,U];\R):\psi(0)=0,\ 
\norm{\psi^{(j)}}\le M_j,\ j=0,1,2\},
\label{eq:prior}
\end{equation}
where all three $M_j>0$ are fixed. No common modulus of continuity of $\psi''$ is required. The anchor is independent of the scan. Data are arbitrary real bounded functions $y$ on $I$ with $\norm{y-D_\psi}\le\delta$, with the supremum taken pointwise. In particular no smoothness, analytic continuation or stochastic model of noise is assumed. Define the deterministic absolute-error minimax risk
\begin{equation}
R(\delta)=\inf_T\sup_{\psi\in\mathcal P}\ 
\sup_{\norm{y-D_\psi}\le\delta}|T(y)-B_\psi(1)|,
\end{equation}
where $T$ ranges over all deterministic estimators of the record.

\begin{theorem}\label{thm:main}
For the experiment above, the exact relative record determines the anchored profile uniquely. There exist $c,C,\delta_0>0$, depending only on the fixed calibrated parameters and caps, such that for every $0<\delta<\delta_0$,
\begin{equation}
c\left(\frac{\log\log(1/\delta)}{\log(1/\delta)}\right)^4
\le R(\delta)\le
C\left(\frac{\log\log(1/\delta)}{\log(1/\delta)}\right)^4.
\label{eq:rate}
\end{equation}
The upper bound is realized by a finite set of readings chosen as a function of $\delta$. In particular, there are constants $0<k<K$ such that for all sufficiently small $\varepsilon>0$, a minimax guarantee $R(\delta)\le\varepsilon$ requires
\[
\delta\le \exp[-k\varepsilon^{-1/4}\log(1/\varepsilon)],
\]
and is ensured by $\delta\le \exp[-K\varepsilon^{-1/4}\log(1/\varepsilon)]$.
All logarithms use fixed dimensionless bias units. No leading constant is asserted.
\end{theorem}
The remainder proves this result. Constants denoted by $C$ can change between estimates but never depend on the unknown profile, the polynomial order or the noise.

\section{Analytic reduction and exact uniqueness}
Set
\[
\kappa=4/w_0^2,\quad t=e^{-\kappa u},\quad a=e^{-\kappa U}\in(0,1),
\quad \beta=1/(\kappa\sigma^2).
\]
The reversed Jacobian $\dd u=-\dd t/(\kappa t)$ gives the exact probability density and weight in $t$,
\begin{equation}
q(t)=\frac{\beta t^{\beta-1}}{1-a^\beta},\quad
W(s,t)=\frac{1-\cos(\pi s\sqrt t)}{2},\qquad a\le t\le 1 .
\end{equation}
The notation $W(s,t)$ henceforth denotes the transformed weight. Both $q$ and its inverse are smooth and bounded on the fixed positive interval. The sine angle lies in $[\pi\sqrt a/4,3\pi/4]$ on the scan, so
\begin{equation}
0< z_*:=\sin^2(\pi\sqrt a/4)\le Z(s)\le1.
\label{eq:z}
\end{equation}
Write $f(t)=\psi(-\log t/\kappa)$ and $g(t)=f(t)-b$. The key centered identities and bounds are
\begin{align}
g(1)&=-b,&\int_a^1 qW(1,t)g(t)\dd t&=0,&\norm g&\le 2M_0,\\
\norm{g'}&\le\frac{M_1}{\kappa a},&
\norm{g''}&\le\frac{M_2/\kappa^2+M_1/\kappa}{a^2}.
\label{eq:gcap}
\end{align}
Indeed $|b|\le M_0$ by positivity, and $f'=-\psi'/(\kappa t)$, $f''=(\psi''/\kappa^2+\psi'/\kappa)/t^2$.

Put $x=s^2$, with measured interval $J=[1/4,9/4]$. Removing the known denominator produces
\begin{align}
F(x)&=Z(\sqrt x)D_\psi(\sqrt x)
=\int_a^1 q(t)g(t)\frac{1-\cos(\pi\sqrt{xt})}{2}\dd t\nonumber\\
&=\sum_{k\ge1}c_k\mu_k x^k,
\qquad c_k=\frac{(-1)^{k+1}\pi^{2k}}{2(2k)!},\quad
\mu_k=\int_a^1 q(t)t^kg(t)\dd t .
\label{eq:series}
\end{align}
The series is entire in $x$, without any square-root branch ambiguity: on compact complex subsets it is uniformly absolutely convergent by the factorial majorant $M_0\sum_{k\ge1}(\pi^2|x|)^k/(2k)!$. It agrees with the exact real scan and obeys $F(1)=0$. In particular there is no zeroth Taylor moment.

If two exact records agree, apply the construction to their difference (the bounds increase at most by a factor two). The entire difference $F$ vanishes on $J$ and hence all its coefficients vanish. Since $c_k\ne0$, the difference of the centered profiles is orthogonal to every polynomial against $tq(t)\dd t$. By uniform polynomial approximation of the continuous difference itself, its squared integral against this strictly positive measure is zero. Thus it is identically zero. The uncentered difference is constant, and the common anchor makes the constant zero. Without the anchor a nonzero constant shift preserves every relative reading but changes $b$ by that constant. This ambiguity is exact and precedes any noise analysis.

\section{Moment estimation entirely on the measured interval}
For the degree-$N$ truncation $F_N$ of \eqref{eq:series}, let $A=9\pi^2/4$ and
\begin{equation}
r_N=\frac{A^{N+1}}{(2N+2)!}
\left(1-\frac{A}{(2N+3)(2N+4)}\right)^{-1}
\label{eq:tail}
\end{equation}
for $N\ge1$ with positive parenthesis. The successive ratio of the nonnegative tail terms $A^k/(2k)!$ is at most $A/[(2N+3)(2N+4)]$ after the first omitted term. Thus
\begin{equation}
\|F-F_N\|_{\infty,J}\le M_0r_N,
\qquad \log r_N=-2N\log N+O(N).
\label{eq:tail1}
\end{equation}
Here and below a subscript on a sup norm specifies its interval. The logarithmic estimate is Stirling's formula.

Choose $N+1$ equally spaced nodes $x_j=1/4+2j/N$, $0\le j\le N$, and sample at the actual pulse settings $s_j=\sqrt{x_j}$. Let $Q_N$ be the polynomial interpolating $Z(s_j)y(s_j)$ there. Nodal discrepancies from $F_N$ are bounded by $E=\delta+M_0r_N$, because $Z\le1$. No values outside the measured interval are used and no analyticity of the data is needed. In particular no noiseless value of $y(1)$ is required.

For a polynomial $H$ let $\|H\|_{\coef}$ be its monomial coefficient $\ell^1$ norm. The Lagrange cardinal polynomial $\ell_j$ has denominator of magnitude $(2/N)^N j!(N-j)!$. Its numerator is a product of $N$ linear factors of coefficient norm at most $13/4$. By submultiplicativity,
\begin{align}
\|\ell_j\|_{\coef}&\le\frac{(13/4)^N(N/2)^N}{j!(N-j)!},\\
\sum_{j=0}^N\|\ell_j\|_{\coef}
&\le (13/4)^N N^N/N!\le (13e/4)^N .
\end{align}
Interpolation reproduces $F_N$, so $\|Q_N-F_N\|_{\coef}\le C_I^N E$ with $C_I=13e/4$. For $1\le k\le n\le N$ estimate $\widehat\mu_k=[x^k]Q_N/c_k$. Since $\pi>1$,
\begin{equation}
\max_{1\le k\le n}|\widehat\mu_k-\mu_k|
\le 2(2n)!C_I^N(\delta+M_0r_N).
\label{eq:moment}
\end{equation}
We deliberately take $N=2n$. The oversampled polynomial separates the factorial penalty for extracting low moments from the much smaller neglected tail: $\log[(2n)!r_{2n}]=-2n\log n+O(n)$. Simply choosing $N=n$ would lose this negative $n\log n$ margin in the present bound. No claim about optimal sampling or oversampling is made.

\section{Signed endpoint kernel and upper minimax bound}
Define $v=(1-t)/(1-a)\in[0,1]$ and $G(v)=g(1-(1-a)v)$. In this variable the measure $tq(t)\dd t$ becomes $\dd\lambda=w(v)\dd v$ where
\[
w(v)=(1-a)tq(t),\qquad t=1-(1-a)v.
\]
Write $l=\min w>0$, $H=\max w<\infty$. The second derivative cap is
$\norm{G''}\le (1-a)^2(M_2/\kappa^2+M_1/\kappa)/a^2$.

\begin{lemma}\label{lem:kernel}
For every integer $m\ge2$ there is a polynomial $K_m$ of degree $5(m-1)+1$ with
\begin{equation}
\int K_m\dd\lambda=1,\quad \int vK_m\dd\lambda=0,\quad
\int v^2|K_m|\dd\lambda\le C m^{-4}.
\label{eq:kernelprop}
\end{equation}
Its sup norm on $[0,1]$ is at most $C m^4$.
\end{lemma}
\begin{proof}
Let $\theta=2\arcsin\sqrt v$ and define
\[
P_m(v)=\left|\frac{1}{m}\sum_{j=0}^{m-1}e^{ij\theta}\right|^2
=\left[\frac{\sin(m\theta/2)}{m\sin(\theta/2)}\right]^2,\quad
S_m=P_m^5
\]
with the limiting value $P_m(0)=1$. Expansion of the finite sum gives
\[
P_m(v)=\frac{m+2\sum_{j=1}^{m-1}(m-j)T_j(1-2v)}{m^2},
\]
where $T_j$ is the Chebyshev polynomial defined by $T_j(\cos\theta)=\cos(j\theta)$. Thus $P_m$ is a nonnegative polynomial of degree $m-1$. The sum and sine-quotient bounds give $P_m\le\min(1,(m^2v)^{-1})$. If $0\le v\le 1/(4m^2)$, then $m\arcsin\sqrt v\le\pi/4$ by $\arcsin z\le\pi z/2$; $\sin z\ge2z/\pi$ on $[0,\pi/2]$ gives $S_m\ge d_0:=(2/\pi)^{10}$ there.

Let $J_r=\int v^r S_m\dd\lambda$ for $r=0,1,2,3$. Splitting at $m^{-2}$ and bounding the second part by $H m^{-10}\int_{m^{-2}}^1 v^{r-5}\dd v$ yields
\begin{equation}
J_r\le C_r m^{-2r-2},\qquad
C_r=H\left(\frac{1}{r+1}+\frac{1}{4-r}\right).
\end{equation}
The moment determinant $\Delta=J_0J_2-J_1^2$ has the exact representation
\[
\Delta=\frac12\iint (v-z)^2 S_m(v)S_m(z)\dd\lambda(v)\dd\lambda(z).
\]
Restrict to the two orders of the intervals $[0,1/(16m^2)]$ and $[1/(8m^2),1/(4m^2)]$. Their lengths are $1/(16m^2),1/(8m^2)$, their separation at least $1/(16m^2)$, and both densities times $S_m$ are at least $ld_0$. Hence
\begin{equation}
\Delta\ge c_\Delta m^{-8},\qquad c_\Delta=(ld_0)^2/32768>0.
\label{eq:det}
\end{equation}
This bound requires no assumption on a limiting rescaled density.

Set $K_m(v)=(J_2-J_1v)S_m(v)/\Delta$. Its mass is one and first moment zero by direct substitution. The root $J_2/J_1$ lies strictly inside $(0,1)$ and the kernel is signed. In particular the Taylor error must be estimated by its \emph{absolute} moment:
\begin{equation}
\int v^2|K_m|\dd\lambda
\le\frac{J_2^2+J_1J_3}{\Delta}
\le \frac{C_2^2+C_1C_3}{c_\Delta}m^{-4}.
\label{eq:absolute}
\end{equation}
Also $|K_m|\le(J_2+J_1)/\Delta\le (C_2+C_1)m^4/c_\Delta$ because $S_m\le1$. This proves the lemma.
\end{proof}

Taylor's integral remainder and \eqref{eq:kernelprop} give
\begin{equation}
\left|\int K_mG\dd\lambda-G(0)\right|
\le \frac{\norm{G''}}{2}\frac{C_2^2+C_1C_3}{c_\Delta}m^{-4}.
\label{eq:approx}
\end{equation}
The endpoint width is of order $m^{-2}$; exact first-moment cancellation removes the first-order error and leaves the fourth power. The signed polynomial is an estimation device, not a physical selection probability.

For $n\ge7$ choose $m=1+\lfloor(n-2)/5\rfloor$, so $d=\deg K_m\le n-1$ and $m\asymp n$. Expand $K_m((1-t)/(1-a))=\sum_{j=0}^{n-1}p_jt^j$, padding with zeros. To bound the coefficients, interpolate the polynomial's own exact values on $d+1$ equally spaced nodes in $[a,1]$. Each cardinal numerator has norm at most $2^d$; its denominator is $[(1-a)/d]^dj!(d-j)!$. Summing and using $d!\ge(d/e)^d$ gives
\[
\sum_j|p_j|\le \left[\frac{4e}{1-a}\right]^d\norm{K_m}
\le C e^{C_a n}
\]
(the constant-polynomial case is immediate). By the measure choice,
\begin{equation}
\int K_mG\dd\lambda=\sum_{j=0}^{n-1}p_j\mu_{j+1}.
\end{equation}
Only positive-index moments enter. The working bias equals $-G(0)$. Define $\widehat b=-\sum_jp_j\widehat\mu_{j+1}$ using \eqref{eq:moment} with $N=2n$. The uniform risk bound is therefore
\begin{equation}
|\widehat b-b|\le C n^{-4}
+C e^{C_a n}(2n)!C_I^{2n}(\delta+M_0r_{2n}).
\label{eq:up}
\end{equation}
For $L=\log(1/\delta)$ sufficiently large choose $n=\lfloor L/(4\log L)\rfloor$. Then $2n\log n/L\to1/2$. The amplified noise logarithm is at most $-L+2n\log n+O(n)\le -L/3$ eventually; the tail logarithm is at most $-2n\log n+O(n)\le -L/3$. Both terms are $o(n^{-4})$. This proves the upper bound of \eqref{eq:rate}. The construction uses $2n+1$ readings; this is sufficient, not a sharp reading-count theorem. We work in the stated deterministic precision model, not a finite-machine-precision arithmetic model.

\section{Anchored weighted Legendre lower bound}
To show sharpness, it is necessary to construct physical profiles obeying all three caps and the anchor, not just an abstract sequence of invisible moments.

Let $L_n$ be the usual Legendre polynomial, $L_n(1)=1$, and
\[
p_n(t)=L_n\left(\frac{2t-1-a}{1-a}\right),\qquad
h_n(t)=\frac{p_n(t)}{tq(t)} .
\]
The shifted Rodrigues formula is
\begin{equation}
p_n(t)=\frac{1}{n!(1-a)^n}\frac{\dd^n}{\dd t^n}[(t-a)(t-1)]^n .
\label{eq:rod}
\end{equation}
Both endpoint zeros of the differentiated polynomial before differentiation have multiplicity $n$. Integrating by parts $n$ times gives no boundary terms, and for $1\le k\le n$ the $n$th derivative of $t^{k-1}$ vanishes. Thus
\begin{equation}
\int_a^1 q(t)t^kh_n(t)\dd t=0\quad(1\le k\le n),\qquad
h_n(1)=1/q(1).
\label{eq:null}
\end{equation}
The endpoint value follows by differentiation at $t=1$. The first subsequent moment is also exact:
\begin{align}
\int_a^1 q(t)t^{n+1}h_n(t)\dd t
&=\frac{1}{(1-a)^n}\int_a^1[(t-a)(1-t)]^n\dd t\nonumber\\
&=(1-a)^{n+1}\frac{(n!)^2}{(2n+1)!}.
\label{eq:live}
\end{align}
This is the beta integral after rescaling. The factor $1/(tq)$ cancels the original weight in the moments, but does not change the physical density.

For $V_j=\|(1/(tq))^{(j)}\|_{\infty,[a,1]}$ ($j=0,1,2$) and $d=2/(1-a)$, $\|L_n\|_{\infty,[-1,1]}\le1$. For example the integral representation averaging $(x+i\sqrt{1-x^2}\cos\phi)^n$ over $0\le\phi\le\pi$ gives this standard bound. Markov's polynomial inequality $\|P'\|_\infty\le n^2\|P\|_\infty$ on $[-1,1]$, applied again to the derivative, gives $\|L_n'\|_\infty\le n^2$, $\|L_n''\|_\infty\le n^4$. Hence
\begin{align}
\norm{h_n}&\le V_0,&
\norm{h_n'}&\le V_1+dV_0n^2,\
\norm{h_n''}&\le V_2+2dV_1n^2+d^2V_0n^4 .
\end{align}
All $V_j$ are finite for the fixed aperture. For $T_n(u)=h_n(e^{-\kappa u})$, the derivatives are $T_n'=-\kappa t h_n'$ and $T_n''=\kappa^2(t^2h_n''+th_n')$. Subtracting $T_n(0)$ affects only the zeroth cap. Consequently
\begin{equation}
\max_{0\le j\le2}\|(T_n-T_n(0))^{(j)}\|_\infty\le C_h n^4
\end{equation}
for all $n\ge1$, where a permissible constant is
\begin{align*}
C_h=\max\{&2V_0,\ \kappa(V_1+dV_0),\\
&\kappa^2(V_1+dV_0+V_2+2dV_1+d^2V_0)\}.
\end{align*}
Fix $\gamma=\min_j M_j/(2C_h)>0$. The profiles
\begin{equation}
\psi_n(u)=\gamma n^{-4}\big[h_n(e^{-\kappa u})-h_n(1)\big]
\label{eq:witness}
\end{equation}
and their negatives are actual members of $\mathcal P$ for every $n\ge1$. Positivity of all caps is essential for this nondegenerate family.

Let $A_n(s)=\int_a^1 q(t)W(s,t)h_n(t)\dd t$. Expanding the exact cosine as in \eqref{eq:series}, using \eqref{eq:null} and $|\int q t^kh_n|\le V_0$, yields the uniform full-interval bound
\begin{equation}
\sup_{s\in I}|A_n(s)|\le V_0r_n/2.
\label{eq:An}
\end{equation}
We must carry the normalization and the working-point baseline exactly. In fact
\begin{align}
B_{\psi_n}(s)&=\gamma n^{-4}\left[\frac{A_n(s)}{Z(s)}-h_n(1)\right],\\
b_n:=B_{\psi_n}(1)&=\gamma n^{-4}\left[\frac{A_n(1)}{Z(1)}-h_n(1)\right],\\
D_{\psi_n}(s)&=\gamma n^{-4}\left[\frac{A_n(s)}{Z(s)}-\frac{A_n(1)}{Z(1)}\right].
\label{eq:baseline}
\end{align}
The first $n$ moments of the uncentered $h_n$ vanish, not those of the actual centered $g_n=\gamma n^{-4}[h_n-A_n(1)/Z(1)]$. The latter obeys the working-point constraint exactly. Its extra constant term is already included through \eqref{eq:baseline}; omitting it would produce a different experiment. The target retains the anchoring subtraction whereas the relative scan cancels it. Combining \eqref{eq:z}, \eqref{eq:An} and \eqref{eq:baseline} gives
\begin{equation}
\|D_{\psi_n}\|_{\infty,I}\le \frac{\gamma V_0}{z_*}n^{-4}r_n,
\qquad |b_n|\ge \frac{\gamma}{2q(1)}n^{-4}
\label{eq:lowerw}
\end{equation}
once $V_0r_n/(2z_*)\le1/(2q(1))$. The working bias is then negative. This is an all-$s$ inequality, not a finite grid or a linearized Rabi calculation.

For every sufficiently small $\delta$, choose $n=\lceil L/\log L\rceil$ with $L=\log(1/\delta)$. Then $n\log n/L\to1$, and the logarithm of the first bound in \eqref{eq:lowerw} is $-2n\log n+O(n)-4\log n+O(1)\le-3L/2$ eventually. The common observation $y\equiv0$ is compatible with both $\psi_n$ and $-\psi_n$ at noise $\delta$. Their targets are $b_n$ and $-b_n$, so any deterministic estimator incurs error at least $|b_n|$ on one of them. Since $n\asymp L/\log L$, the second estimate in \eqref{eq:lowerw} proves the lower bound of \eqref{eq:rate} at every sufficiently small noise level, not just along a sequence.

\section{Precision inversion and scope}
Set $X=\varepsilon^{-1/4}$. By \eqref{eq:rate}, a guarantee $R(\delta)\le\varepsilon$ requires $L/\log L\ge c^{1/4}X$ and is ensured by $L/\log L\ge C^{1/4}X$ for the respective constants in the theorem. For $L=A_0X\log X$ with fixed $A_0>0$, $L/\log L\sim A_0X$ as $X\to\infty$. Monotonicity of $L/\log L$ for $L>e$ gives the stated necessary and sufficient exponential scales; the factor $1/4$ in $\log X$ is absorbed into constants. For noise outside the small-noise range, monotonicity of the minimax risk and its positive lower bound at any fixed sufficiently small noise preclude a guarantee for arbitrarily small $\varepsilon$. This completes the proof of Theorem~\ref{thm:main}.

The order follows from three distinct mechanisms: squared-radius endpoint localization with a second-order Taylor remainder, attenuation of scan moments by $(2k)!$, and an anchored smooth family that saturates the endpoint scale while remaining invisible up to a factorial remainder. In contrast to a native moment-sequence observation \cite{gerth}, extracting the moments here is itself a highly unstable step. Analytic uniqueness is therefore not a promise of practical absolute calibration.

This theorem is conditional on an exact on-axis anchor, calibrated pulse-area scale, fixed compact aperture and known thermal distribution. The constants need not be uniform as $a\downarrow0$ or the jet caps degenerate. Without an anchor, even perfect relative scans allow an additive alias. The prior restricts radial functions in $u=r^2$; smoothness only in $r$ is not the same assumption. The profile is an effective bias, not a reconstruction of a Maxwell-constrained optical field. Unknown gain, density, aperture, anchor error, azimuthal or general two-dimensional structure, drift and correlated temporal selection are excluded. The proof gives neither a corrected measured fine-structure constant nor an apparatus performance forecast, a shot count, a sharp finite-reading count, or a leading minimax constant. The comparison with the cited works is targeted, not a claim of exhaustive priority.

\section{Reproducible diagnostics}
The analytic inequalities above establish the general theorem. The following finite calculations illustrate separate algebraic and numerical checks at two illustrative apertures, not measured device parameters. The companion scripts are independent of the proof's choice of asymptotic constants.

\paragraph{Illustration 1 (cosine-sum kernel and normalized lower profiles).}
Take $\sigma^2=4$, $w_0^2=32$, $a=1/2$ (so $U=8\log2$, $\beta=2$, $q=8t/3$), unit jet caps and $\gamma=1/4$. For this illustration $h_n=(3/8)t^{-2}L_n(4t-3)$; bounds $|h_n|\le3/2$, $|h_n'|\le 6+6n^2$ and $|h_n''|\le36+48n^2+24n^4$ verify admissibility after scaling with the chain rule. Exact rational computations verify the moment nulls, kernel mass, cancellation, shifted moment representation, and interpolation cardinal bound at representative orders. For $m=2,4,8,12$, the computed $m^4(J_2^2+J_1J_3)/\Delta$ is respectively $2.4710771$, $2.8585181$, $2.9949560$, $3.0275112$. Interpolation uses $N=2n$ for $n=3,5,8$.

\begin{table}[htbp]
\centering
\caption{Illustrative normalized lower witnesses for $a=1/2$. The middle numerical columns use a 64-term series at 110 decimal digits (no interval arithmetic); the sampled maximum is over 21 points and is not a continuum certificate. The last column evaluates the analytic all-$s$ bound in \eqref{eq:lowerw}, rounded for display.}
\label{tab:lower}
\begin{tabular}{r r r r}
\toprule
$n$ & $b_n$ & Sampled $\max|D_{\psi_n}|$ & All-$s$ bound\\
\midrule
8 & $-2.2888184\times10^{-5}$ & $4.9822\times10^{-17}$ & $7.1745\times10^{-8}$\\
12 & $-4.5211227\times10^{-6}$ & $8.6020\times10^{-27}$ & $5.3073\times10^{-14}$\\
16 & $-1.4305115\times10^{-6}$ & $2.0511\times10^{-37}$ & $5.5116\times10^{-21}$\\
24 & $-2.8257017\times10^{-7}$ & $1.2214\times10^{-60}$ & $6.1914\times10^{-37}$\\
\bottomrule
\end{tabular}
\end{table}
Here $n^4|b_n|$ is approximately $0.09375$ for the displayed orders. Table~\ref{tab:lower} deliberately distinguishes small sampled residuals from the analytic full-interval upper bound, which is sufficient for the minimax argument and need not approximate the true norm tightly.

\paragraph{Illustration 2 (independent exact rational route).}
With $a=1/3$, $\beta=3$ and $q=81t^2/26$, the polynomial $P_m$ is alternatively obtained from $U_{m-1}(\sqrt{1-v})^2/m^2$, where $U_j$ is the Chebyshev polynomial of the second kind, defined by $U_j(\cos\phi)=\sin((j+1)\phi)/\sin\phi$. The square is even in its argument. The total weighted kernel polynomial splits at the rational sign-change root $J_2/J_1$, allowing exact integration of its absolute second moment:
\[
\int_0^1 v^2|K_m|\dd\lambda
=\int_0^{J_2/J_1}v^2K_m\dd\lambda
-\int_{J_2/J_1}^1v^2K_m\dd\lambda.
\]
The polynomial checks confirm the following scaled determinant and moment values (decimals only for display).
\begin{table}[htbp]
\centering
\caption{Independent exact rational kernel diagnostics at $a=1/3$, $\beta=3$. The triangle upper is derived in \eqref{eq:absolute}.}
\begin{tabular}{r r r r}
\toprule
$m$ & $m^8\Delta$ & $m^4\int v^2|K_m|\dd\lambda$ & $m^4$ triangle upper\\
\midrule
3 & 0.28035811 & 0.63062911 & 2.46132072\\
5 & 0.35392517 & 0.74364203 & 2.79524968\\
7 & 0.37832926 & 0.78799808 & 2.90709982\\
9 & 0.38904419 & 0.81142239 & 2.95918553\\
\bottomrule
\end{tabular}
\end{table}
The independent Rodrigues calculation checks \eqref{eq:null} and \eqref{eq:live}, rather than importing built-in Legendre polynomials. For $n=3,6,9$ the first live moments are exactly $4/2835$, $32/6567561$, and $256/13637071305$. A separate Newton forward-difference interpolant on the measured $x$-interval uses the alternating rational unit nodal errors $(-1)^j$. With spacing $h=2/N$ and forward difference operator $\nabla_+ e_j=e_{j+1}-e_j$, the Newton polynomial is
\[
Q(x)=\sum_{k=0}^N (\nabla_+^k e)_0
\frac{\prod_{i=0}^{k-1}(x-x_i)}{h^k k!}.
\]
The empty product is one. For $N=2n$, $n=3,6,9$, the ratios of the exact coefficient norm of this interpolant to $(13/4)^NN^N/N!$ are approximately $0.081685807$, $0.0072020953$, and $0.00064015083$. These are independent finite diagnostics of the degree and amplification accounting; they do not replace its uniform proof. All rational assertions in this second diagnostic, including the absolute-moment inequality, are exact.

\section{Conclusion}
Within the specified radial experiment, a complete nonlinear relative scan plus one independently trusted on-axis anchor uniquely determines the absolute working bias. The sharp deterministic risk decays only as the fourth power of the log-log/log ratio. This order is both achievable by an explicit signed endpoint estimator and unavoidable even with access to the entire continuous record. The requisite noise precision is therefore stretched exponential in the inverse desired accuracy with an additional logarithmic factor in the exponent. The quantitative obstruction is not an exact continuum alias after anchoring; it is the factorial suppression of admissible high-degree profiles.

\paragraph{Reproducibility statement.}
The companion archive contains this canonical manuscript, its compiled PDF, the bibliography, both mathematical diagnostic implementations and a standalone replay entry point. It uses synthetic, fully specified inputs only; no historical private data are needed for the mathematical replay.

\paragraph{AI disclosure.} This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.

\begingroup\small
\bibliographystyle{unsrt}
\bibliography{references}
\endgroup
\end{document}